\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=25mm]{geometry}
\usepackage{microtype,booktabs,graphicx,xcolor,titlesec,fancyhdr,caption}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{accent}{HTML}{1F3A68}
\hypersetup{pdftitle={The Fourier truncation error of Dirac-type operators in interpolated lattice gauge fields},pdfauthor={Pedro Caceres}}
\titleformat{\section}{\sffamily\bfseries\large\color{accent}}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize}{\thesubsection.}{0.5em}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\T}{\mathbb{T}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\footnotesize\color{accent}PREPRINT \hfill 17 December 2026}\\[-6pt]
\noindent{\color{accent}\rule{\textwidth}{1.2pt}}
\vspace{4pt}

{\raggedright\sffamily\bfseries\LARGE The Fourier truncation error of Dirac-type operators in interpolated lattice gauge fields\par}
\vspace{9pt}
\noindent{\sffamily\bfseries Pedro Caceres}\\[2pt]
{\small Universidad Europea de Valencia, Valencia, Spain\\
\href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es} \,$\cdot$\, ORCID \href{https://orcid.org/0000-0002-6540-8993}{0000-0002-6540-8993} \,$\cdot$\, \href{https://pedrocaceres.ai}{pedrocaceres.ai}}
\vspace{8pt}

\noindent\colorbox{accent!6}{\parbox{\dimexpr\textwidth-2\fboxsep}{\small\textbf{\sffamily Abstract.}
Recent proposals define chiral gauge theories by coupling continuum fermions to a lattice gauge field that has been interpolated to the continuum. The simplest interpolations are continuous, but their field strength jumps between lattice cells. We study the error made when the squared Dirac operator in such a field is computed with a finite Fourier basis. For abelian fields on the two-dimensional torus with zero flux and plaquette-wise constant field strength $F$, we prove that a simple eigenvalue $\lambda$ and its Galerkin approximation $\lambda_K$ with modes $|k_1|,|k_2|\le K$ satisfy
\[
\lambda_K-\lambda=\frac{1}{3\pi K^3}\sum_{\text{walls}}\int [F]^2|\psi|^2\,d\ell+O(K^{-4}),
\]
where $[F]$ is the jump of $F$ across a wall between cells and $\psi$ is the normalised eigenfunction. The vector potential is taken in the global Landau gauge. The leading term is computable from the numerical solution, so it can be subtracted. On a regular lattice, and after averaging over the cutoff, we also prove the next term, of order $K^{-4}$, which comes from the corners where four cells meet. For nonzero flux we prove the same leading term in a Landau-level basis, for fields that depend on one coordinate. In numerical tests with $K=64$ the measured error agrees with the two-term formula within $0.13\%$ for all 25 eigenvalues tested, and the subtraction reduces the median error by a factor of about $1400$. Tests at flux 1, 2 and 3 use the exact zero mode as reference and agree with the prediction. In a gauge where the normal component of the potential jumps, the error is of order $K^{-1}$ instead of $K^{-3}$.

}}

\section{Introduction}
Witten \cite{Witten}, following Craig \cite{Craig} and in parallel with Hsu \cite{Hsu}, describes a regularization of chiral gauge theories in which the gauge field lives on a lattice, is interpolated to a continuum field, and is then coupled to continuum chiral fermions. The interpolation constructed in \cite[Section 3]{Witten} is continuous, but its first derivatives are not, so the field strength is discontinuous across the boundaries of lattice cells. Witten states that this should not interfere with the definition and, referring to earlier work of Hsu \cite{Hsu95}, that a numerical evaluation is likely to be more efficient with a smooth field. He gives no error estimate. Numerical tests by Misumi \cite{Misumi} in two dimensions use smooth interpolations, with a Fourier--Galerkin basis at zero flux and Landau cutoffs at unit flux. They do not establish independence from the interpolation profile.

This note quantifies the effect of the discontinuities in a setting where it can be proved. The quantities that enter the proposals, the modulus of the chiral determinant and the $\eta$-invariant, are computed from spectra of second-order operators of the type $D^\dagger D$. We ask how fast the eigenvalues of such an operator converge when it is restricted to a finite Fourier basis.

The contributions are the following.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item An asymptotic formula, with explicit constant, for the truncation error of a simple eigenvalue at zero flux (Theorem~\ref{thm:main}), and a correction that uses only the computed eigenvector (Corollary~\ref{cor:post}).
\item The next term in the expansion, which comes from the corners of the cells (Theorem~\ref{thm:corner}).
\item The leading term for nonzero flux in a Landau-level basis, for fields that depend on one coordinate (Theorem~\ref{thm:flux}).
\item The dependence of the rate on the gauge (Remark~\ref{rem:gauge}).
\item Numerical tests at flux 0, 1, 2 and 3 (Section~\ref{sec:num}).
\end{enumerate}

\paragraph{Relation to earlier work.} The third-order rate is known. Norton and Scheichl \cite{NS} studied plane-wave methods for two-dimensional Schr\"odinger operators with discontinuous scalar potentials. They proved eigenvalue bounds of order $K^{-3+\varepsilon}$ for every $\varepsilon>0$, with unspecified constants \cite[Theorem 4.6]{NS}, and observed $K^{-3}$ numerically. They treat general Lipschitz interfaces, but no magnetic potential and no leading constant. Canc\`es et al.\ \cite{Cances} analyse post-processing of plane-wave approximations, where the correction is computed from the residual in a larger basis. Here the correction is a closed expression in the jumps of $F$. To our knowledge, the constants in Theorems~\ref{thm:main}--\ref{thm:flux} have not been given before.

\section{Setting}\label{sec:setting}
Let $\T^2=(\mathbb{R}/2\pi\mathbb{Z})^2$, divided into rectangular cells by the lines $x=x_i$ and $y=y_j$. Let $F$ be real, constant in each cell, with $\int F=0$. Let $\Delta\varphi=F$ and
\begin{equation}\label{eq:A}
A=h+(-\partial_y\varphi,\ \partial_x\varphi),\qquad h\in\mathbb{R}^2 .
\end{equation}
Then $\nabla\!\cdot\! A=0$ and $\partial_xA_y-\partial_yA_x=F$. A lattice gauge field with small plaquette angles and zero total flux determines such a field: the plaquette angles fix $F$ and the remaining holonomies fix $h$, so that all link holonomies are reproduced up to a gauge transformation. This is the abelian, two-dimensional case of the construction in \cite{Witten} up to a gauge transformation: there the field in each cell solves Maxwell's equations, which in two dimensions force $F$ to be constant in the cell. We use the gauge \eqref{eq:A}, which we call the global Landau gauge.

With $p=-i\nabla$ and $\sigma=\pm1$, the two chiral blocks of the squared Dirac operator are
\begin{equation}\label{eq:H}
H=(p-A)^2-\sigma F=p^2+W,\qquad W=-2A\cdot p+|A|^2-\sigma F .
\end{equation}
Let $P$ be the projection onto the span of $e_k=(2\pi)^{-1}e^{ik\cdot x}$ with $|k|_\infty\le K$, and $Q=1-P$. The Galerkin eigenvalues are those of $PHP$. For a simple eigenvalue $\lambda$ with $H\psi=\lambda\psi$ and $\norm{\psi}=1$, let $\lambda_K,\psi_K$ be the Galerkin eigenpair converging to it, with $\norm{\psi_K}=1$ and $\ip{\psi}{\psi_K}>0$. Norms without index are in $L^2$.

\section{The wall term}\label{sec:thm}
For a wall $x=x_i$ write $[F]$ for the difference of the values of $F$ on its two sides, and similarly for $y=y_j$. Set
\begin{equation}\label{eq:C}
\mathcal{C}[\psi]=\sum_{\text{walls}}\int[F]^2\,|\psi|^2\,d\ell .
\end{equation}

\begin{theorem}\label{thm:main}
Let $\lambda$ be a simple eigenvalue of $H$. Then
\begin{equation}\label{eq:main}
\lambda_K-\lambda=\frac{\mathcal{C}[\psi]}{3\pi K^3}+O(K^{-4})\qquad(K\to\infty),
\end{equation}
where the constant in the remainder depends on $F$, $h$ and $\lambda$.
\end{theorem}

The functional $\mathcal{C}$ depends only on the gauge-invariant quantities $[F]$ and $|\psi|^2$. It is nonnegative, in agreement with the variational principle. The eigenvalue $\lambda_K$ itself depends on the gauge, because the Fourier space is not gauge invariant (Remark~\ref{rem:gauge}).

\subsection{Regularity}
Let $\B$ be the space of $f\in L^2(\T^2)$ with $\sup_{R\ge1}R\sum_{|k|\ge R}|\hat f_k|^2<\infty$. This is the Besov space $B^{1/2}_{2,\infty}$, and $f\in\B$ if and only if $\norm{f(\cdot+t)-f}\le C|t|^{1/2}$ for all $t$. We use three facts. (i) Piecewise constant functions on the cells are in $\B$. (ii) Bounded Fourier multipliers map $\B$ to itself. (iii) If $f\in\B$ and $g\in C^{0,\alpha}$ with $\alpha\ge1/2$, then $fg\in\B$, because $\norm{(fg)(\cdot+t)-fg}\le\norm{g}_\infty\norm{f(\cdot+t)-f}+\norm{g(\cdot+t)-g}_\infty\norm{f}$.

\begin{lemma}\label{lem:reg}
$A$ and $\nabla\psi$ are in $C^{0,\alpha}$ for every $\alpha<1$. The first derivatives of $A$ and the second derivatives of $\psi$ are in $\B$. With $g=W\psi$ and $h_0=|A|^2\psi-2A\cdot p\,\psi$,
\begin{equation}\label{eq:tails}
\sum_{|k|_\infty>K}|\hat g_k|^2\le\frac{C}{K},\qquad
\sum_{|k|_\infty>K}\frac{|\hat h_{0,k}|^2}{|k|^2}\le\frac{C}{K^5},\qquad
\norm{Q\psi}\le CK^{-5/2},\qquad \norm{Q\psi}_{H^1}\le CK^{-3/2}.
\end{equation}
\end{lemma}
\begin{proof}
$F\in L^\infty$ gives $\varphi\in W^{2,q}$ for all $q<\infty$, so $A\in W^{1,q}\subset C^{0,\alpha}$. The derivatives of $A$ are obtained from $F$ by the multipliers $k_ik_j/|k|^2$, so they are in $\B$ by (i) and (ii). Since $p^2\psi=\lambda\psi-W\psi$, elliptic regularity and a bootstrap give $\psi\in W^{2,q}$ for all $q<\infty$, hence $\nabla\psi\in C^{0,\alpha}$. Then $g=h_0-\sigma F\psi$, where $h_0$ is H\"older continuous with exponent $\alpha$ and $F\psi\in\B$ by (iii), so $g\in\B$. The second derivatives of $\psi$ are obtained from $p^2\psi$ by bounded multipliers and are in $\B$. Each term of $\nabla h_0$ is a product of a function in $\B$ and H\"older functions with exponent above $1/2$, or is H\"older, so $\nabla h_0\in\B$. The second bound in \eqref{eq:tails} follows from $|\hat h_{0,k}|^2|k|^{-2}=|(\nabla h_0)\hat{\;}_k|^2|k|^{-4}$. The last two follow from $\hat\psi_k=-\hat g_k/(|k|^2-\lambda)$ for $|k|^2>\lambda$.
\end{proof}

\subsection{An exact identity}
\begin{lemma}\label{lem:id}
For $K^2>\lambda$, with $R=(p^2-\lambda)^{-1}$ on the range of $Q$,
\begin{equation}\label{eq:id}
\lambda_K-\lambda=\frac{\ip{RQW\psi}{QW\psi_K}}{\ip{\psi}{\psi_K}} .
\end{equation}
\end{lemma}
\begin{proof}
In the sense of quadratic forms, $\ip{\psi}{H\psi_K}=\lambda\ip{\psi}{\psi_K}$ and $\ip{P\psi}{H\psi_K}=\lambda_K\ip{\psi}{\psi_K}$. Subtracting, and using that $p^2$ commutes with $P$, gives $(\lambda_K-\lambda)\ip{\psi}{\psi_K}=-\ip{Q\psi}{W\psi_K}$. Applying $Q$ to $H\psi=\lambda\psi$ gives $Q\psi=-RQW\psi$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:main}}
\emph{Step 1: reduction to $\psi$.} The standard theory of Galerkin approximation \cite{BO} gives $\norm{\psi-\psi_K}_{H^1}\le C\norm{Q\psi}_{H^1}\le CK^{-3/2}$. Hence $1-\ip{\psi}{\psi_K}=\tfrac12\norm{\psi-\psi_K}^2=O(K^{-3})$. Since $W:H^1\to L^2$ is bounded,
\[
|\ip{Q\psi}{W(\psi_K-\psi)}|\le C\norm{Q\psi}\,\norm{\psi_K-\psi}_{H^1}\le CK^{-5/2}K^{-3/2}=CK^{-4}.
\]
By \eqref{eq:id} and \eqref{eq:tails}, and since replacing $|k|^2-\lambda$ by $|k|^2$ changes the sum by a relative amount $O(K^{-2})$,
\[
\lambda_K-\lambda=\sum_{|k|_\infty>K}\frac{|\hat g_k|^2}{|k|^2}+O(K^{-4}).
\]

\emph{Step 2: only $F\psi$ contributes.} Let $u=F\psi$, so $g=h_0-\sigma u$. By \eqref{eq:tails}, $h_0$ contributes $O(K^{-5})$ and, by Cauchy--Schwarz, the cross term contributes $O(K^{-3/2}K^{-5/2})=O(K^{-4})$. It remains to evaluate $S_K=\sum_{|k|_\infty>K}|\hat u_k|^2/|k|^2$.

\emph{Step 3: one direction.} Consider $|k_1|>K$ and all $k_2$. In the sense of distributions, $\partial_xu=r+\mu$ with $r=F\partial_x\psi\in\B$ and $\mu=\sum_i\delta(x-x_i)\,m_i(y)$, where $m_i(y)=[F]_i(y)\,\psi(x_i,y)$. Thus $ik_1\hat u_k=\hat r_k+\hat\mu_k$ and
\begin{equation}\label{eq:mu}
\hat\mu_k=\frac{1}{\sqrt{2\pi}}\sum_ie^{-ik_1x_i}\,\hat m_i(k_2),\qquad |\hat m_i(k_2)|\le\frac{C}{1+|k_2|},
\end{equation}
because $m_i$ is piecewise $C^1$ with finitely many jumps. The contribution of $r$ is at most $K^{-4}\sum_{|k_1|>K}|\hat r_k|^2=O(K^{-5})$, and the cross term is $O(K^{-4})$. In the contribution of $\mu$ we replace $1/|k|^2$ by $1/k_1^2$. The error is
\begin{equation}\label{eq:rep}
\sum_{|k_1|>K}\sum_{k_2}\frac{|\hat\mu_k|^2}{k_1^4}\,\frac{k_2^2}{k_1^2+k_2^2}\le C\sum_{|k_1|>K}\frac1{k_1^4}\sum_{k_2}\frac{1}{k_1^2+k_2^2}\le C\sum_{|k_1|>K}\frac{1}{|k_1|^5}=O(K^{-4}).
\end{equation}
By Parseval in $y$ the main part is
\[
\frac1{2\pi}\sum_{|k_1|>K}\frac1{k_1^4}\int\Bigl|\sum_ie^{-ik_1x_i}m_i(y)\Bigr|^2dy .
\]
The diagonal terms give $\frac1{2\pi}\bigl(\frac{2}{3K^3}+O(K^{-4})\bigr)\sum_i\int|m_i|^2dy$. The off-diagonal terms contain $\sum_{k>K}e^{\pm ik\theta}k^{-4}$ with $\theta=x_i-x_j\not\equiv0$, which is $O(K^{-4})$ by summation by parts.

\emph{Step 4: both directions.} The set $|k|_\infty>K$ is the union of $|k_1|>K$ and $|k_2|>K$. The second set is treated as the first and gives the horizontal walls. On the intersection, $|\hat u_k|^2\le2(|\hat\mu_k|^2+|\hat r_k|^2)/k_1^2$ and \eqref{eq:mu} give a contribution of at most $C\sum_{k_1,k_2>K}k_1^{-2}k_2^{-2}(k_1^2+k_2^2)^{-1}+O(K^{-5})=O(K^{-4})$. Adding the two directions gives \eqref{eq:main}. \qed

\begin{corollary}\label{cor:post}
$\displaystyle\lambda_K-\frac{\mathcal{C}[\psi_K]}{3\pi K^3}=\lambda+O(K^{-4})$.
\end{corollary}
\begin{proof}
The trace on a wall is bounded from $H^1(\T^2)$ to $L^2$, so $\mathcal{C}[\psi_K]=\mathcal{C}[\psi]+O(K^{-3/2})$.
\end{proof}

\begin{remark}
Since $\sum_{k>K}k^{-4}=\frac13(K+\frac12)^{-3}+O(K^{-5})$, we use $K+\frac12$ in place of $K$ in the computations. This does not affect \eqref{eq:main}.
\end{remark}
\begin{remark}
To reach an absolute tolerance $\tau$ without correction one needs $K\approx(\mathcal{C}[\psi]/3\pi\tau)^{1/3}$ modes per direction. If the field strength is smooth the leading term in \eqref{eq:main} vanishes. This does not contradict \cite{NS}, where smoothing is found not to be beneficial. There, smoothing replaces the problem by an approximation and adds an error. Here, a smooth interpolation is an alternative definition of the continuum field.
\end{remark}

\begin{remark}\label{rem:gauge}
The theorem requires the gauge \eqref{eq:A}. Let $A'=A+\nabla\chi$, where $\chi$ is continuous and $\partial_n\chi$ jumps across walls. The spectrum of $H$ does not change, but the eigenfunction becomes $e^{i\chi}\psi$ and its normal derivative jumps by $i[\partial_n\chi]e^{i\chi}\psi$. Its Fourier coefficients then decay like $k^{-2}$ in the normal direction, the squared $H^1$ distance to the Fourier space is of order $K^{-1}$, and so is the eigenvalue error. For $(p-\chi')^2+V$ on the circle, with $V=\pm0.7$ and $\chi'=\pm0.4$ on the two halves and Bloch momentum $0.3$, the measured orders for the three lowest eigenvalues between $K=64$ and $K=128$ are $1.00$, and $2.96$ to $2.97$ when $\chi'=0$. An implementation should therefore transform the interpolated field to a gauge in which all components of $A$ are continuous before truncating.
\end{remark}

\section{The corner term}\label{sec:corner}
In this section the walls form a regular lattice: $x_i=x_0+2\pi i/n_x$ and $y_j=y_0+2\pi j/n_y$. Let $N$ be a common multiple of $n_x$ and $n_y$, and let $\langle\,\cdot\,\rangle$ denote the average over the $N$ cutoffs $K,\dots,K+N-1$. At a corner $c$ let $\Delta_cF=F_{++}-F_{+-}-F_{-+}+F_{--}$ be the mixed difference of the four adjacent cells, and set
\begin{equation}
\mathcal{S}[\psi]=\sum_c(\Delta_cF)^2|\psi(c)|^2 .
\end{equation}

\begin{theorem}\label{thm:corner}
Let $\lambda$ be a simple eigenvalue of $H$. Then, as $K\to\infty$,
\begin{equation}\label{eq:two}
\langle\lambda_K\rangle-\lambda=\frac{\mathcal{C}[\psi]}{3\pi}\bigl\langle(K+\tfrac12)^{-3}\bigr\rangle-\Bigl(\frac1{8\pi}+\frac1{2\pi^2}\Bigr)\frac{\mathcal{S}[\psi]}{K^4}+o(K^{-4}).
\end{equation}
\end{theorem}

The proof evaluates the terms that were only bounded in Section~\ref{sec:thm}. Write $E_1=\{|k_1|>K\}$ and $E_2=\{|k_2|>K\}$, and let $\varepsilon>0$ be arbitrarily small. Walls parallel to the $y$ axis are called vertical.

\begin{lemma}\label{lem:third}
For every $s<2$,
\begin{equation}\label{eq:third}
\partial_x^2h_0=\sum_i\delta(x-x_i)J_i(y)+\kappa,\qquad J_i\in L^\infty,\quad\kappa\in L^s(\T^2),
\end{equation}
and the same holds with $x$ and $y$ exchanged. For $1<s<2$ and $\kappa\in L^s$, $\sum_{R\le|k|<2R}|\hat\kappa_k|^2\le CR^{4/s-2}$.
\end{lemma}
\begin{proof}
We have $\Delta\partial_x\partial_y\varphi=\sum_c\Delta_cF\,\delta_c$. Also $\Delta\psi=W\psi-\lambda\psi$, and $\partial_x\partial_y(F\psi)$ is the sum of a finite measure on walls and corners and a function in $L^q$ for all $q<\infty$, while $\partial_x\partial_y(h_0-\lambda\psi)$ is the derivative of a function in $L^q$. In two dimensions, $\Delta v$ equal to a finite measure implies $v\in W^{1,s}$ for $s<2$. Hence $\partial_x\partial_y\varphi$ and $\partial_x\partial_y\psi$ are in $W^{1,s}$. Now $\partial_x^3\varphi=\partial_xF-\partial_y\partial_x\partial_y\varphi$ and $\partial_x^3\psi=\partial_x(W\psi-\lambda\psi)-\partial_y\partial_x\partial_y\psi$ are each the sum of a measure on the vertical walls with bounded density and a function in $L^s$. The mixed third derivatives are in $L^s$. Inserting this in $h_0=|A|^2\psi+2iA\cdot\nabla\psi$, where $A$ and $\nabla\psi$ are continuous and the products of two first derivatives of $A$ and $\nabla\psi$ are in $L^q$, gives \eqref{eq:third}. The last claim follows from the Hausdorff--Young and H\"older inequalities, since the shell contains $O(R^2)$ modes.
\end{proof}

\subsection{Proof of Theorem \ref{thm:corner}}
\emph{Step 1: the replacement of $\psi_K$ by $\psi$ costs $o(K^{-4})$.} Let $w=Q\psi$ and $v=P(\psi_K-\psi)$, so that $\psi_K-\psi=v-w$. From the two eigenvalue equations, $(PHP-\lambda)v=(\lambda_K-\lambda)\psi_K+PWw$. Since $W:L^2\to H^{-1}$ is bounded, the right side is $O(K^{-5/2})$ in $H^{-1}$. The component of $v$ along $\psi_K$ is $1-\ip{\psi}{\psi_K}=O(K^{-3})$, and $PHP-\lambda$ is uniformly invertible from $H^1$ to $H^{-1}$ on the complement, so $\norm{v}_{H^1}=O(K^{-5/2})$ and $\ip{w}{Wv}=O(K^{-5})$.

It remains to bound $\ip{w}{Ww}$. The terms without derivatives are $O(\norm{w}^2)=O(K^{-5})$. For $\ip{w}{A\cdot p\,w}$, Steps 2 and 3 of Section~\ref{sec:thm} give $w=w_1+w_2+O(K^{-5/2})$ in $H^1$, where $\hat w_{1,k}=\sigma\hat\mu_k/(ik_1|k|^2)$ on $E_1$ and zero elsewhere, and $w_2$ is the analogous term for horizontal walls on $E_2\setminus E_1$. From \eqref{eq:mu}, $\norm{p_yw_1}^2\le C\sum_{|k_1|>K}k_1^{-2}\sum_{k_2}|k|^{-4}=O(K^{-4})$, so $\ip{w_1}{A_yp_yw_1}=O(K^{-9/2})$. For the $x$ component write
\[
w_1=\sum_i\sum_{k_2}G(x-x_i,k_2)\,b_i(k_2)\,e^{ik_2y},\qquad G(x,k_2)=\sum_{|k_1|>K}\frac{e^{ik_1x}}{ik_1(k_1^2+k_2^2)},\qquad \sum_{k_2}|b_i(k_2)|^2<\infty .
\]
$G$ is real and odd in $x$, and $\partial_xG$ is even. If $A_x$ is replaced by its value on the wall $x=x_i$, the term with both factors on that wall vanishes, because $\int G(x,k_2)\,\partial_xG(x,k_2')\,dx=0$. The replacement costs a factor $|x-x_i|^{\alpha}$. Summation by parts gives $|G(x,k_2)|\le C|x|^{-1}K^{-1}(K^2+k_2^2)^{-1}$, so $\norm{|x|^{\alpha}G(\cdot,k_2)}=O(K^{-5/2-\alpha})$ for $0<\alpha<\frac12$, and the cost is $O(K^{-4-\alpha})$. For two different walls, the same bound for $G$ and $|\partial_xG|\le C|x|^{-1}K^{-2}$, used on each side of the midpoint between the walls, give $O(K^{-9/2})$. For the mixed terms, $\norm{p_xw_2}=O(K^{-2})$, and $\ip{w_1}{A_yp_yw_2}=\ip{p_y(A_yw_1)}{w_2}=O(K^{-9/2+\varepsilon})$ since $\partial_yA_y\in L^q$ for all $q<\infty$. The remainder contains only modes with $|k|>K$, so it is $O(K^{-7/2})$ in $L^2$ and, since $A\cdot p$ is symmetric, its terms are $O(K^{-5})$. Hence $\ip{w}{Ww}=o(K^{-4})$, and
\[
\lambda_K-\lambda=\sum_{|k|_\infty>K}\frac{|\hat g_k|^2}{|k|^2}+o(K^{-4}).
\]

\emph{Step 2: the cross terms.} On $E_1$ write $ik_1\hat u_k=\hat\mu_k+\hat r_k$, $ik_1\hat r_k=\hat\rho_k+\hat\nu_k$ and $(ik_1)^2\hat h_{0,k}=\hat J_k+\hat\kappa_k$. Here $\rho$ has density $[F]_i\,\partial_x\psi$ on the vertical walls, $\nu=F\partial_x^2\psi\in L^2$, and $J,\kappa$ are as in Lemma~\ref{lem:third}. The products of $\hat\mu$ with $\hat\rho$ and with $\hat J$ for one wall carry a factor that is odd in $k_1$ and sum to zero over $\pm k_1$. For two different walls, summation by parts in $k_1$ gives $O(K^{-5})$. The products of $\hat\mu$ with $\hat\nu$ and $\hat\kappa$ are $O(K^{-9/2+\varepsilon})$ by Cauchy--Schwarz and Lemma~\ref{lem:third}, and those of $\hat r$ with $\hat r$ and $\hat h_0$ are $O(K^{-5})$. The set $E_2\setminus E_1$, which is symmetric in $k_2$, is treated in the same way. Only $|\hat\mu_k|^2$ remains.

\emph{Step 3: one direction.} On $E_1$,
\[
\frac1{k_1^2|k|^2}=\frac1{k_1^4}-\frac{k_2^2}{k_1^4|k|^2}.
\]
The first term gives the main part of Step 3 of Section~\ref{sec:thm}. Its diagonal part is $\frac1{2\pi}\cdot\frac23(K+\frac12)^{-3}\sum_i\int|m_i|^2dy+O(K^{-5})$. Its off-diagonal part is a combination of tails $\sum_{k>K}e^{ik\theta}k^{-4}=e^{i(K+1)\theta}K^{-4}/(1-e^{i\theta})+O(K^{-5})$ with $\theta=2\pi j/n_x\not\equiv0$, and the average over $N$ consecutive cutoffs removes the $K^{-4}$ part. For the second term, $m_i$ jumps by $\Delta_cF\,\psi(c)$ at each corner $c=(x_i,y_c)$, so
\[
ik_2\,\hat m_i(k_2)=\frac1{\sqrt{2\pi}}\sum_c\Delta_cF\,\psi(c)\,e^{-ik_2y_c}+\hat d_i(k_2),\qquad d_i=[F]_i\,\partial_y\psi(x_i,\cdot)\in L^2 .
\]
Since $\sum_{k_2}(k_1^2+k_2^2)^{-1}=\pi/|k_1|+O(e^{-2\pi|k_1|})$, with exponentially small sums when a phase $e^{ik_2\theta}$, $\theta\not\equiv0$, is present, and since the terms with $\hat d_i$ contribute $O(|k_1|^{-3/2})$,
\[
\sum_i\sum_{k_2}\frac{k_2^2|\hat m_i(k_2)|^2}{k_1^2+k_2^2}=\frac{\mathcal{S}[\psi]}{2|k_1|}+O(|k_1|^{-3/2}).
\]
With the factor $\frac1{2\pi}$ from \eqref{eq:mu} and $\sum_{|k_1|>K}|k_1|^{-5}\sim\frac12K^{-4}$, the second term contributes $-\mathcal{S}/(8\pi K^4)+o(K^{-4})$. Pairs of different walls contribute $O(K^{-5})$. The horizontal walls contribute the same amount, so the two directions give $-\mathcal{S}/(4\pi K^4)$.

\emph{Step 4: the intersection.} $E_1\cap E_2$ has been counted twice and is subtracted once. There
\[
-k_1k_2\hat u_k=\frac1{2\pi}\sum_c\Delta_cF\,\psi(c)\,e^{-ik\cdot c}+\hat z_k ,
\]
where $z$ is the sum of measures on the walls with densities in $L^2$ and a function in $L^2$. Its square contributes $o(K^{-5})$ and the cross term $o(K^{-4})$. Different corners contribute $O(K^{-5})$ by summation by parts. The diagonal part is
\[
\frac{\mathcal{S}}{4\pi^2}\sum_{|k_1|,|k_2|>K}\frac{1}{k_1^2k_2^2|k|^2}\sim\frac{\mathcal{S}}{\pi^2K^4}\int_1^\infty\!\!\int_1^\infty\frac{ds\,dt}{s^2t^2(s^2+t^2)}=\frac{\mathcal{S}}{\pi^2K^4}\Bigl(\frac12-\frac\pi8\Bigr).
\]
The total coefficient of $\mathcal{S}/K^4$ is $-\frac1{4\pi}-\frac1{2\pi^2}+\frac1{8\pi}=-\frac1{8\pi}-\frac1{2\pi^2}$. \qed

\section{Nonzero flux}\label{sec:flux}
At flux $n_\Phi\ge1$ the eigenfunctions are sections of a nontrivial bundle and the Fourier basis is replaced by Landau levels. We consider fields that depend on $x$ only,
\[
A=(0,\ Bx+a(x)),\qquad B=\frac{n_\Phi}{2\pi},
\]
where $a$ is $2\pi$-periodic, continuous and piecewise linear, so that $F=B+a'$ jumps at the walls. The expansion $\psi(x,y)=\sum_me^{imy}f_m(x)$ decomposes $H$ into $n_\Phi$ operators on the real line,
\begin{equation}\label{eq:line}
H_r=-\frac{d^2}{dx^2}+(Bx+a_r(x))^2-\sigma(B+a_r'(x)),\qquad a_r(x)=a(x+2\pi r/n_\Phi),\quad r=0,\dots,n_\Phi-1 .
\end{equation}
Let $h_n$ be the normalised eigenfunctions of $H^{(0)}=-d^2/dx^2+B^2x^2$ with eigenvalues $E_n=(2n+1)B$. We keep the levels $n<N$, that is, $E_n<E$ with $E=2BN$. Let $x_j$, $j\in\mathbb{Z}$, be the walls on the line and $s_j$ the jump of $a_r'$ at $x_j$.

\begin{theorem}\label{thm:flux}
Let $\lambda$ be a simple eigenvalue of $H_r$ with real normalised eigenfunction $f$, and $\lambda_N$ its approximation in the span of $h_0,\dots,h_{N-1}$. Then
\begin{equation}\label{eq:flux}
\lambda_N-\lambda=\frac{1}{3\pi E^{3/2}}\sum_js_j^2f(x_j)^2+O(E^{-2}).
\end{equation}
\end{theorem}

This is \eqref{eq:main} with $K$ replaced by $\sqrt E$, since the sum equals $\mathcal{C}[\psi]$ for the corresponding section on the torus.

\begin{proof}
Let $W=H_r-H^{(0)}=2Bxa_r+a_r^2-\sigma(B+a_r')$ and $u=Wf$. The function $f$ and its first two derivatives are bounded by $Ce^{-cx^2}$, so $u$ is smooth between walls, with the same decay for $u,u',u''$. Its jump at $x_j$ is $[u]_j=-\sigma s_jf(x_j)$. Integrating by parts between walls,
\begin{equation}\label{eq:cn}
E_n\ip{h_n}{u}=\sum_j\bigl(h_n'(x_j)[u]_j-h_n(x_j)[u']_j\bigr)+\int h_n\,(-u''+B^2x^2u)\,dx .
\end{equation}
For $|x|\le c\sqrt n$, variation of constants for $h_n''+E_nh_n=B^2x^2h_n$ and the values at $x=0$ give
\[
h_n(x)=\alpha_n\cos\theta_n(x)+O\bigl(n^{-3/4}(1+|x|^3)\bigr),\qquad h_n'(x)=-\sqrt{E_n}\,\alpha_n\sin\theta_n(x)+O\bigl(n^{-1/4}(1+|x|^3)\bigr),
\]
with $\theta_n(x)=\sqrt{E_n}\,x-n\pi/2$ and $\alpha_n^2=\frac{2B}{\pi\sqrt{E_n}}(1+O(n^{-1}))$. For larger $|x|$ the functions $h_n,h_n'$ are polynomially bounded in $n$ and the Gaussian decay of $u$ makes the contribution negligible. Therefore
\[
\ip{h_n}{u}^2=\frac{2B}{\pi}E_n^{-3/2}\Bigl|\sum_j[u]_j\sin\theta_n(x_j)\Bigr|^2+O(n^{-2}).
\]
As in Section~\ref{sec:thm}, with $H^{(0)}$ in place of $p^2$ and its form norm in place of $H^1$, the exact identity \eqref{eq:id} holds, the discarded part of $f$ is $O(E^{-5/4})$ in $L^2$ and $O(E^{-3/4})$ in the form norm, and
\[
\lambda_N-\lambda=\sum_{n\ge N}\frac{\ip{h_n}{u}^2}{E_n}+O(E^{-2}).
\]
Expand the square with $2\sin\theta_n(x_i)\sin\theta_n(x_j)=\cos(\sqrt{E_n}(x_i-x_j))-(-1)^n\cos(\sqrt{E_n}(x_i+x_j))$. The alternating part, summed by parts, is $O(E^{-2})$. For $i\ne j$ the first part is compared with $\int_E^\infty\cos(\sqrt s(x_i-x_j))s^{-5/2}ds=O(E^{-2})$, with an error of the same order. All bounds grow at most linearly in $|x_i|+|x_j|$, which the decay of $f$ absorbs. The terms $i=j$ give
\[
\frac{2B}{\pi}\cdot\frac12\sum_{n\ge N}E_n^{-5/2}\sum_j[u]_j^2=\frac{2B}{\pi}\cdot\frac12\cdot\frac{1}{3B}E^{-3/2}\sum_js_j^2f(x_j)^2+O(E^{-7/2}).\qedhere
\]
\end{proof}

\begin{remark}\label{rem:int}
The first part of the terms $i\ne j$, together with the diagonal, equals
\begin{equation}\label{eq:int}
\frac1\pi\int_{\sqrt E}^\infty\Bigl|\sum_js_jf(x_j)e^{-ikx_j}\Bigr|^2\frac{dk}{k^4}
\end{equation}
up to the error in comparing the sum with the integral. It describes the interference between walls, which is visible at moderate cutoffs.
\end{remark}

\section{Numerical tests}\label{sec:num}
All computations were done in Python with NumPy and SciPy. No parameter is fitted.

\subsection{Zero flux}
The torus is divided into $4\times4$ plaquettes. The values of $F$ are independent standard normal variables with the mean removed, and $h$ is uniform in $[0.15,0.45]^2$. We compute the five lowest eigenvalues for five configurations with $\sigma=1$. The Fourier coefficients of $F$ and $A$ are exact, and $|A|^2$ is computed on a $1024^2$ grid. The reference is $K=160$, and its own predicted error is included in the comparison. Errors are averaged over four consecutive cutoffs $K,\dots,K+3$, which is one period of the interference between walls.

\begin{table}[h]\centering\small
\caption{Zero flux: ratio of measured to predicted error (median and range over 25 eigenvalues) and median absolute error before and after the corrections.}\label{tab:a}
\begin{tabular}{@{}rccccc@{}}\toprule
 & \multicolumn{2}{c}{measured / predicted} & \multicolumn{3}{c}{median absolute error}\\ \cmidrule(lr){2-3}\cmidrule(l){4-6}
$K$ & wall term & wall and corner & uncorrected & wall & wall and corner\\ \midrule
8 & 0.9650 [0.9448, 1.0003] & 1.0288 [1.0089, 1.0718] & $1.8\times10^{-4}$ & $6.4\times10^{-6}$ & $5.4\times10^{-6}$\\
16 & 0.9779 [0.9681, 0.9950] & 1.0108 [1.0056, 1.0179] & $3.0\times10^{-5}$ & $7.2\times10^{-7}$ & $3.6\times10^{-7}$\\
32 & 0.9861 [0.9817, 0.9950] & 1.0033 [1.0019, 1.0047] & $4.4\times10^{-6}$ & $6.7\times10^{-8}$ & $1.6\times10^{-8}$\\
64 & 0.9917 [0.9895, 0.9963] & 1.0006 [1.0002, 1.0012] & $5.7\times10^{-7}$ & $5.1\times10^{-9}$ & $4.1\times10^{-10}$\\
\bottomrule\end{tabular}\end{table}

Table~\ref{tab:a} shows the results. The ratio for the wall term alone tends to 1 with a deficit that decreases with $K$, as Theorem~\ref{thm:main} requires. With the corner term of Theorem~\ref{thm:corner} the residual error decreases faster than $K^{-4}$ for $K\ge16$, as the remainder $o(K^{-4})$ requires.

\subsection{Nonzero flux}
We use \eqref{eq:line} with $\sigma=1$, $r=0$ and flux $1$, $2$ and $3$. The lowest eigenvalue is exactly $0$, with $f\propto\exp(-\int(Bx+a))$, so the computed value is itself the error and no numerical reference is needed. There are eight walls per period. The values of $a'$ are normal with standard deviation $0.6$ and the mean removed.

\begin{table}[h]\centering\small
\caption{Nonzero flux, $12\le\sqrt E\le20$: ratio of the computed zero-mode eigenvalue to the prediction. The pointwise columns give the median and, in parentheses, the standard deviation over five configurations and 17 cutoffs. The last column is the range over configurations of the ratio for the wall term \eqref{eq:flux} averaged over one period, $12\le\sqrt E<20$.}\label{tab:b}
\begin{tabular}{@{}ccccc@{}}\toprule
flux & points & wall term & with interference \eqref{eq:int} & wall term, averaged\\ \midrule
1 & 85 & 1.007 (0.168) & 1.0015 (0.0240) & 0.9853--1.0063\\
2 & 85 & 1.007 (0.170) & 1.0073 (0.0297) & 0.9845--1.0131\\
3 & 85 & 1.007 (0.176) & 1.0067 (0.0350) & 0.9856--1.0166\\
\bottomrule\end{tabular}\end{table}

Table~\ref{tab:b} shows that the wall term has the correct size but fluctuates with the cutoff, and that \eqref{eq:int} accounts for most of the fluctuation. Averaged over one period, the wall term alone agrees with the measured error within $1.7\%$.

\begin{figure}[h]\centering
\includegraphics[width=\textwidth]{figure1.png}
\caption{(a) Median eigenvalue error at zero flux before and after the corrections. (b) Ratio of measured to predicted error for all 25 eigenvalues. (c) The same ratio for the zero mode at flux 1, for five configurations and 25 cutoffs. In (b) and (c) the value 1 is exact agreement.}\label{fig:1}
\end{figure}

\section{Discussion}
The leading truncation error of an eigenvalue is determined by the jumps of the field strength between cells and by the density of the eigenfunction on the cell walls. For the numerical evaluation of fermions in interpolated fields this has three consequences. The cutoff needed for a given accuracy can be estimated in advance. The error can be reduced by subtracting \eqref{eq:main} or \eqref{eq:two}, without a larger basis. The potential should be brought to a gauge in which it is continuous, since otherwise the order drops from three to one.

\paragraph{Scope.} The theorems concern simple eigenvalues of abelian fields in two dimensions, at zero flux for general plaquette values and at nonzero flux for fields that depend on one coordinate. The modulus of the determinant and the $\eta$-invariant involve the whole spectrum, and their truncation error requires estimates that are uniform in $\lambda$. In four dimensions the zeroth-order term of the squared Dirac operator is $\frac12\sigma^{\mu\nu}F_{\mu\nu}$, and the argument of Section~\ref{sec:thm} suggests the same formula with $|\frac12\sigma^{\mu\nu}[F_{\mu\nu}]\psi|^2$ integrated over the three-dimensional walls. These two extensions are left for future work.

\section*{Code availability}
The Python code that produces Tables~\ref{tab:a} and \ref{tab:b}, Figure~\ref{fig:1} and the example in Remark~\ref{rem:gauge} is available from the author on request, at \href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es}.

\section*{Acknowledgements}
The derivations, the code and the text were prepared with the assistance of Claude (Anthropic). The author is responsible for the content.

\end{document}